\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern,microtype}
\usepackage{tikz,enumitem}
\setlist[enumerate]{nosep,leftmargin=1.9em}
\usetikzlibrary{calc}
\usepackage[hidelinks,hyperfootnotes=false]{hyperref}
\hypersetup{pdftitle={A bound for partial quadrangles and completion to generalized quadrangles},
  pdfauthor={Krystal Guo}}

\newcommand{\GQ}{\mathrm{GQ}}
\newcommand{\PQ}{\mathrm{PQ}}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cQ}{{\mathcal Q}}
\newcommand{\cS}{{\mathcal S}}
\newcommand{\T}{{\mathsf T}}
\DeclareMathOperator{\Aut}{Aut}

\definecolor{wadaA}{HTML}{A84222} % Brick Red
\definecolor{wadaB}{HTML}{F37F94} % Eosine Pink
\definecolor{paper}{HTML}{FFFFFF}
\colorlet{ink}{wadaA!40!black}
\colorlet{accent}{wadaA}
\colorlet{muted}{ink!65!paper}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{A bound for partial quadrangles and\\
completion to generalized quadrangles}
\author{Krystal Guo}
\date{\vspace{-2em}}

\begin{document}
\maketitle
{\renewcommand\thefootnote{}%
\footnotetext{Korteweg-de Vries Institute for Mathematics,
University of Amsterdam, Amsterdam, The Netherlands.
Email \href{mailto:k.guo@uva.nl}{\nolinkurl{k.guo@uva.nl}}.}}

\begin{abstract}
We prove that a proper partial quadrangle with parameters $(s,t,\mu)$
satisfies $\mu\le st/(s+1)$, unless it is the pentagon. We show that equality
holds if and only if the partial quadrangle is obtained from a generalized
quadrangle of order $(q,q^2)$ by deleting a point and its neighbours, or from
one of order $(q,q^2-q)$ by deleting an ovoid, where $q=s+1$.
For order $(q,q^2)$ this gives a new proof of a 1991 theorem of Ivanov and
Shpectorov; for order $(q,q^2-q)$ the reconstruction of the generalized
quadrangle is new.
Swartz (\href{https://arxiv.org/abs/2612.45508}{arXiv:2612.45508})
proved that there is no generalized quadrangle of order $(q,q^2-q)$ for $q\ge3$.
Thus there is no partial quadrangle with parameters $(q-1,q^2-q,(q-1)^2)$ for
$q\ge3$, and the Petersen graph is the only one when $q=2$.
All of these results have been verified in Lean.
\end{abstract}

\section{Introduction}

A \emph{partial quadrangle} $\PQ(s,t,\mu)$~\cite{cameron} is a nonempty
finite geometry of points and lines, where $s,t$ are positive integers.
Each line has $s+1$ points,
each point lies on $t+1$ lines and two distinct points lie on at most
one line. Points on a common line are \emph{collinear}.
The neighbours of a point are the other points collinear with it.
There are two further axioms~\cite{bdd}.
\begin{enumerate}
\item[(i)] A point off a line is collinear with at most one point of that line.
\item[(ii)] Two noncollinear points have exactly $\mu$ common neighbours.
\end{enumerate}
Adjacency in the \emph{point graph} is collinearity of distinct points.
In a \emph{generalized quadrangle} $\GQ(s,t)$, axiom~(i) holds with
\emph{exactly one} in place of \emph{at most one}. This is the
\emph{quadrangle axiom}, and it implies~(ii) with $\mu=t+1$.
A partial quadrangle is \emph{proper} if $1\le\mu<t+1$.

\begin{theorem}\label{thm:main}
Let $\cQ$ be a proper $\PQ(s,t,\mu)$ and put $q=s+1$.
Unless $\cQ$ is the pentagon with its edges as lines,
\[
                    \mu\le \frac{st}{s+1}.
\]
Equality holds if and only if
\begin{enumerate}
\item[(a)] $\cQ$ is obtained from a $\GQ(q,q^2)$ by deleting a point and
all its neighbours, or
\item[(b)] $\cQ$ is the Petersen graph with its edges as lines.
\end{enumerate}
\end{theorem}

Deletion removes the specified points from every line and discards the
empty lines. For $q=2$, case~(a) gives the Clebsch graph with its edges
as lines~\cite[p.~179]{vanhove}. The pentagon is a $\PQ(1,1,1)$.

Call two lines \emph{parallel} if they are equal or if they are disjoint
and no point of one is collinear with a point of the other.
For a line $L$ put
\[
 C_L=L\cup\{x\notin L : x\text{ has no neighbour on }L\}.
\]
If $L$ lost a point $z$ in~(a), then $C_L$ consists of the surviving
neighbours of $z$. The shortened lines through $z$ are parallel and
cover $C_L$. They tell us where to put back $z$.

In 2003 De Clerck, Durante and Thas proved the bound and classified
equality when the dual is fully embedded in $\PG(3,t)$~\cite[Theorem~2]{dcdt}.
Their proof uses the dual of parallelism. In 2011 Vanhove showed that
two distinct parallel lines suffice for the bound. At equality,
parallelism is an equivalence relation and each class has at most
$\mu+s+1$ lines, with equality precisely when the class of $L$ covers $C_L$.
Vanhove also settled the case $s=1$ of the equality problem
and noted that the pentagon was the only known proper exception to
the bound~\cite[Section~6.8.2]{vanhove}.

\begin{theorem}[Completion]\label{thm:completion}
Let $\cQ$ be a proper $\PQ(s,t,\mu)$ with $\mu=st/(s+1)$, and put $q=s+1$.
Each parallel class has $\mu+q$ lines. Add one new point per class,
on all its lines. There are two cases.
\begin{enumerate}
\item[(a)] $t=q^2$. There is a unique partition of the new points into
sets of $q$ for which adding a further point $p$ and taking each part
together with $p$ as a line gives a $\GQ(q,q^2)$.
\item[(b)] $t=q^2-q$. The result is already a $\GQ(q,q^2-q)$.
The new points form an \emph{ovoid}, a set meeting every line exactly once.
\end{enumerate}
In each case every isomorphism between two such partial quadrangles
extends uniquely to an isomorphism of the completions preserving the deleted sets.
\end{theorem}

Swartz's recent preprint~\cite[Theorem~1.1]{swartz} shows that there is no
$\GQ(q,q^2-q)$ for $q\ge3$. Thus part~(b) of Theorem~\ref{thm:completion}
implies that there is no $\PQ(q-1,q^2-q,(q-1)^2)$ for any integer $q\ge3$
(Corollary~\ref{thm:family}), and the Petersen graph is the only one when $q=2$.
This nonexistence result and the equality case of Theorem~\ref{thm:main}
depend on Swartz's preprint; the bound itself and
Theorem~\ref{thm:completion} do not.

Cameron~\cite{cameron} showed that the deletion in~(a) gives a
$\PQ(q-1,q^2,q^2-q)$; the point graph is strongly regular by a theorem of
Cameron, Goethals and Seidel~\cite{cgs}, \cite[Theorem~1.3.11]{bvm}, since a
$\GQ(q,q^2)$ attains equality in a Krein condition.
The recognition of this family is due to Ivanov and
Shpectorov~\cite[Theorem~A(i)]{is}. Brouwer and Haemers gave a short
proof using the sets $C_L$~\cite{bh92}, \cite[Section~9.7.2]{bh}.
For part~(b), Makhnev observed that deleting an ovoid of a $\GQ(q,q^2-q)$
gives a $\PQ(q-1,q^2-q,(q-1)^2)$~\cite[p.~913]{makhnev99}; the point graph
is strongly regular by a theorem of Haemers~\cite[Theorem~2.1.7]{haemers},
\cite[Theorem~9.4.1]{bh}, since the ovoid attains both the Hoffman and
Cvetkovi\'c bounds for cocliques.
We prove the converse. In the embedded case, $t=q(q-1)$ must be a prime
power, which forces $q=2$ without Swartz's theorem~\cite[Section~3.1]{dcdt}.

Stroppel gave axioms for the geometries obtained from a generalized quadrangle
by deleting a point and its neighbours, constructed the same completion and
showed that isomorphisms extend~\cite[Theorems~1 and~2]{stroppel}.
Pralle~\cite{pralle} gave axioms that cover both kinds of deletion.
Theorem~\ref{thm:completion} assumes only the equality $\mu=st/(s+1)$.

Our proof treats both families together. At equality the principal
submatrix of $sI-A$ on $C_L$ is a graph Laplacian, where $A$ is the
adjacency matrix of the point graph. We use its quadratic form to bound
the cut between $C_L\cap C_M$ and the rest of $C_L$. This proves that
the class of $L$ covers $C_L$ except possibly for $\PQ(3,12,9)$.
There the kernel of the same Laplacian finishes the argument.

\section{The bound and its equality parameters}\label{sec:bound}

Let $X$ be the point graph of a proper $\PQ(s,t,\mu)$, with adjacency
matrix $A$. Write $\one$ and $J$ for the all-ones vector and matrix, and
$\chi_S$ for the characteristic vector of $S$. Every neighbourhood
induces $t+1$ disjoint cliques of order $s$, by axiom~(i).
Thus $X$ is strongly regular with parameters
\[
 (n,k,s-1,\mu),\qquad k=s(t+1),\qquad n=1+k+kst/\mu.
\]
Here $k$ is the valency. Counting paths of length two from a fixed point
to its nonneighbours gives the number $n$ of vertices.

\begin{lemma}\label{lem:bound}
Except for the pentagon, $\mu\le st/(s+1)$. Equality holds precisely
when the second largest eigenvalue of $X$ is $s$.
\end{lemma}
\begin{proof}
We have $F(A)=\mu J$, where
$F(z)=z^2-(s-1-\mu)z-(k-\mu)$.
The eigenvalues other than $k$ are the roots of $F$, one positive, say
$r$, and one negative. Now
\[
 F(s-1)=s(\mu-t-1)<0,\qquad F(s)=(s+1)\mu-st.
\]
Thus $r>s-1$, and the bound is equivalent to $r\ge s$, with equality
precisely when $r=s$. This suffices when $r$ is an integer.

If $r$ is not an integer, the two roots are conjugate irrationals and
have equal multiplicities. Taking the trace of $A$ gives
$\mu-s+1=2k/(n-1)$. This integer lies strictly between $0$ and $2$,
so $\mu=s$ and $n-1=2k$. The formula for $n$ gives $t=1$, whence
$s=\mu=1$ by properness. The connected $2$-regular graph on five
vertices is the pentagon.
\end{proof}

For the rest of this section and the next, assume equality.
Since $s$ and $q=s+1$ are coprime, there is a positive integer $h$ with
\[
 t=qh,\qquad \mu=sh,\qquad d=q+\mu,\qquad
 n=1+(q+1)k=q^2t+q(q-h).
\]
Put $P=sI-A$. Then $P\one=-st\one$ and
$P^2=dP+\mu J$. By axiom~(i),
\begin{equation}\label{eq:C}
 \chi_{C_L}=\one+P\chi_L,\qquad
 |C_L|=qd,\qquad P\chi_{C_L}=d(\chi_{C_L}-\one).
\end{equation}
Indeed the last two identities follow by summing the first and applying
$P$ to it, respectively. In particular $X[C_L]$ is $s$-regular and each
point outside $C_L$ has $d$ neighbours in $C_L$.

\begin{lemma}\label{lem:classes}
For any lines $L,M$,
\[
 |C_L\cap C_M|=d\,|M\cap C_L|=d\,|L\cap C_M|.
\]
Two lines are parallel if and only if their sets $C_L,C_M$ coincide.
Each parallel class has at most $d$ lines.
\end{lemma}
\begin{proof}
Taking the inner product of $\chi_{C_L}$ with $\one+P\chi_M$ in~\eqref{eq:C}
gives $qd+d(|M\cap C_L|-q)=d|M\cap C_L|$.
Interchanging $L$ and $M$ gives the other equality.
Now $C_L=C_M$ holds precisely when
$M\subseteq C_L$. A line different from $L$ that meets $L$ has just
one point in $C_L$, so containment is equivalent to parallelism.
The lines in a class are disjoint and lie in a set of $qd$ points.
\end{proof}

Write $C_\alpha=C_L$ for $L$ in the class $\alpha$, and call $\alpha$
\emph{full} if it has $d$ lines, or equivalently if its lines cover $C_\alpha$.
For classes $\alpha,\beta$
put $b_{\alpha\beta}=|M\cap C_\alpha|$ for $M\in\beta$.
By Lemma~\ref{lem:classes} this is well defined, symmetric, and less than
$q$ if $\alpha\ne\beta$.

Fix $\alpha$, put $a=|\alpha|$, and write $b_M=|M\cap C_\alpha|$.
The weight $(b_M-1)(b_M-2)$ is nonnegative and vanishes at $1$ and $2$.
Counting incidences and ordered adjacent pairs in $C_\alpha$ gives
\[
 \sum_M b_M=qd(t+1),\qquad \sum_M b_M(b_M-1)=qds.
\]
There are $n(t+1)/q$ lines, so
$\sum_M(b_M-1)=s(q-h)(t+1)$.
Subtract twice this last sum from the second and omit the $a$ terms
with $b_M=q$. Since $(q-h)(t+1)=d+qh(s-h)$, we obtain
\begin{equation}\label{eq:count}
 \sum_{M\notin\alpha}(b_M-1)(b_M-2)
   =s\big((q-2)(d-a)-2qh(s-h)\big).
\end{equation}

\begin{proposition}\label{prop:two}
We have $h=s$ or $h=q$, so $(t,\mu)$ is either
$(q^2-q,(q-1)^2)$ or $(q^2,q^2-q)$.
\end{proposition}
\begin{proof}
The eigenvalues other than $k$ are $s$ and $-(1+\mu)$.
By the trace, the latter has multiplicity
\[
 g=\frac{k+s(n-1)}{d}=\frac{q^2k}{d}.
\]
Thus $P$ has $g$ positive eigenvalues. Its principal submatrix on a
neighbourhood is positive definite, since the induced graph is a disjoint
union of cliques of order $s$. Interlacing gives $g\ge k$, or $d\le q^2$,
so $h\le q$.

Suppose $h<s$. As $d\mid q^2k$, the congruences
\[
 q^2\equiv s(q-h),\qquad k\equiv s(h-s)\pmod d
\]
and $\gcd(s,d)=1$ give $d\mid(s-h)(s-h+1)$.
Since $d=s(h+1)+1>h(h+1)$, we must have $s-h>h$.
But every summand in~\eqref{eq:count} is nonnegative, and $a\ge1$ gives
\[
 0\le(q-2)(d-1)-2qh(s-h)
   =q(h-1)(2h-s)-2(s-h)<0.\qedhere
\]
\end{proof}

\section{Every parallel class is full}\label{sec:full}

By Proposition~\ref{prop:two}, $d$ is $q^2-q+1$ or $q^2$.
A line contained in $C_\alpha$ belongs to $\alpha$ and is a component
of the $s$-regular graph $X[C_\alpha]$. Thus if $\alpha$ is full,
every line outside $\alpha$ meets $C_\alpha$ in at most one point.
Conversely, if a point of $C_\alpha$ lies on no line of $\alpha$,
any edge of $X[C_\alpha]$ through that point gives a line of a class
$\beta\ne\alpha$ with $b_{\alpha\beta}\ge2$.

We use the positive semidefinite matrix
\[
 B=P+\frac{s}{q^2}J.
\]
On $\one^\perp$ it has eigenvalues $0$ and $d$, and on $\one$ it has
eigenvalue $s(n/q^2-t)=s(q-h)/q\ge0$. The coefficient of $J$ gives
\begin{equation}\label{eq:B}
 B\chi_L=\chi_{C_\alpha}-\tfrac1q\one,\qquad
 \chi_M^\T B\chi_L=b_{\alpha\beta}-1 \qquad (L\in\alpha,\ M\in\beta).
\end{equation}
In particular the squared length of a line in this form is $s$.
For a vector $f$ supported on $C_\alpha$ with sum zero,
\begin{equation}\label{eq:lap}
 f^\T B f=\sum_{xy\in E(X[C_\alpha])}(f_x-f_y)^2,
\end{equation}
since the principal submatrix of $P$ on $C_\alpha$ is the Laplacian.

\begin{lemma}\label{lem:cut}
If $\alpha\ne\beta$ and $b=b_{\alpha\beta}\ge2$, then
$q=4$, $d=13$, $b=2$ and $|\alpha|+|\beta|\le7$.
\end{lemma}
\begin{proof}
Put $C=C_\alpha$ and $D=C\cap C_\beta$, so $|D|=db$.
Let $\partial D$ be the cut between $D$ and $C\setminus D$ in $X[C]$.
For $L\in\alpha$ and $M\in\beta$, put
\[
 f=\chi_D-\frac bq\chi_C,\qquad
 u=\chi_M-\frac{b-1}s\chi_L .
\]
The first vector has sum zero, so $f^\T B\chi_L=0$ by~\eqref{eq:B}.
We have subtracted the component along $\chi_L$ from $\chi_M$ to
minimize $u^\T Bu$ without changing $f^\T Bu$. By~\eqref{eq:B}
and~\eqref{eq:lap},
\[
 f^\T Bf=|\partial D|,\qquad f^\T Bu=\frac{db(q-b)}q,\qquad
 u^\T Bu=s-\frac{(b-1)^2}s=\frac{(q-b)(q+b-2)}s .
\]
Cauchy--Schwarz and the degree bound on both sides of the cut give
\begin{equation}\label{eq:cut}
 \frac{s d^2 b^2(q-b)}{q^2(q+b-2)}
       \le |\partial D|\le sd\min\{b,q-b\}.
\end{equation}
Thus, writing $w=\max\{b,q-b\}$ and using $(q+1)d\ge q^3+1$,
\[
 bw\le\frac{q^2}{d}(q+b-2)
       <(1+1/q)(q+b-2)<q+b\le w+2b.
\]
Hence $b(b-1)\le w(b-1)<2b$, so $b=2$. Substitution gives
$q\le2w<q+1$, whence $b=q-b$ and $q=4$.

Now $|\partial D|=6d-2e$, where $e$ is the number of edges in $X[D]$.
Each line of $\alpha$ or $\beta$ contributes a distinct edge. Hence
by~\eqref{eq:cut}
\[
 |\alpha|+|\beta|\le e\le 3d-\frac{3d^2}{16}.
\]
This rules out $d=16$ and gives $e\le7$ for $d=13$.
\end{proof}

\begin{theorem}\label{thm:full}
Every parallel class has $d$ lines.
\end{theorem}
\begin{proof}
Suppose otherwise and take a smallest class $\alpha$, of size $a$.
By Lemma~\ref{lem:cut} we have $q=4$, $d=t+1=13$ and
$b_{\beta\gamma}\in\{0,1,2\}$ for distinct classes.
Thus $n=196$, $g=48$ and $|C_\alpha|=52$.
Every class that is not full has a partner with intersection number $2$,
so has at most $7-a$ lines. In particular $a\le3$.

Write $C=C_\alpha$. By~\eqref{eq:count} exactly $3(13-a)$ lines
are disjoint from $C$, since only $b_M=0$ contributes to the sum.
These lines form whole classes $\beta$ with $C_\beta\cap C=\varnothing$.
None is full, since the same count for a full class gives no disjoint lines.
Thus the number $p$ of distinct sets $C_\beta$ disjoint from $C$ satisfies
\begin{equation}\label{eq:many}
 p\ge\frac{3(13-a)}{7-a}.
\end{equation}

We bound $p$ using the components of the cubic graph $X[C]$.
If $W$ is a component, then $f=\chi_W-(|W|/52)\chi_C$ has
$f^\T B f=0$ by~\eqref{eq:lap}, so $Bf=0$.
Looking at a point outside $C$ shows that it has $13|W|/52=|W|/4$
neighbours in $W$. Thus $4$ divides $|W|$.
A component of order four is a clique, hence a line by axiom~(i).
There are $a$ such components and all others have at least eight points.
The number $\kappa$ of components therefore satisfies
\[
 \kappa\le a+\frac{52-4a}{8}.
\]

Let $U$ consist of the vectors in the column space of $B$ that vanish on
$C$. The rank of $B$ is $g+1=49$, and its principal submatrix on $C$
is a Laplacian plus $\tfrac3{16}J$. Its kernel consists of the vectors
constant on each component with total sum zero. Restriction of the
column space to $C$ therefore has rank at least $52-(\kappa-1)$, so
\[
 \dim U\le49-(52-\kappa+1)=\kappa-4\le\frac{a+5}{2}.
\]
As $B\one=\tfrac34\one$, the column space of $B$ contains $\one$ and
hence, by~\eqref{eq:B}, every $\chi_{C_\beta}$.
So $U$ contains the characteristic vectors of our $p$ sets and of
their complements in $V(X)\setminus C$, as well as those of the empty
set and $V(X)\setminus C$. They are distinct, of weights $52,92,0,144$.
A space of dimension $r$ contains at most $2^r$ binary vectors,
since some $r$ coordinates determine each vector.
Consequently $2p+2\le2^{\dim U}$.
If $a\le2$ this gives $p\le3$, and if $a=3$ it gives $p\le7$.
But~\eqref{eq:many} gives $p\ge6$ and $p\ge8$, respectively.
\end{proof}

\begin{remark}
The hypothesis on class sizes in Vanhove's Theorem~6.8.8~\cite{vanhove}
is now automatic. In fact the differences
$\chi_L-\chi_M$ for parallel lines span the $s$-eigenspace.
They lie in it by~\eqref{eq:C}. If an $s$-eigenvector is orthogonal
to all these differences, its sums on lines in a class are equal.
Their total is zero since $\chi_{C_L}=\one+P\chi_L$ is orthogonal to
the eigenspace. Hence all line sums vanish. But the point--line incidence
matrix $N$ satisfies $NN^\T=(t+1)I+A$, which acts on this eigenspace
as the positive scalar $t+1+s$. Thus the eigenvector is zero.
\end{remark}

\section{Completion and deletion}\label{sec:completion}

We now have a point to add for each parallel class. It remains to decide
which, if any, of these points have to be collinear.

\begin{proof}[Proof of Theorem~\ref{thm:completion}]
Call the points of $\cQ$ old. By Theorem~\ref{thm:full}, each
$C_\alpha$ is the union of the $d$ lines of $\alpha$. Add the point
$\infty_\alpha$ to these lines. Its old neighbours are the points of $C_\alpha$.

Fix $\alpha$. Each point $x$ outside $C_\alpha$ has $d$ neighbours
there on distinct lines through $x$, so exactly $t+1-d=h-s$ lines
through $x$ miss $C_\alpha$. By Lemma~\ref{lem:classes}, a line of
$\beta$ misses $C_\alpha$ precisely when $C_\beta$ is disjoint from $C_\alpha$.

If $h=s$, no two sets $C_\alpha$ are disjoint. If $h=q$, there is
exactly one line through $x$ missing $C_\alpha$. Hence the sets
$C_\beta$ disjoint from $C_\alpha$ partition its complement.
Together with $C_\alpha$ they partition the $q^4$ points into $q$ sets
of size $q^3$. Each of the $q$ sets determines this same partition,
since the other $q-1$ sets cover its complement.
Thus the classes fall into groups of $q$.
There are $n(t+1)/(qd)=q(t+1)$ classes in this case.
Add one more point $p$ and for each group take its $q$ new points
together with $p$ as a line.

Every line now has $q+1$ points. Old points retain their $t+1$ lines.
Each $\infty_\alpha$ is on $d+(h-s)=t+1$ lines, and $p$, when present,
is on one line for each of the $t+1$ groups.
Two points lie on at most one line since the lines of a class were
disjoint and the groups partition the classes.
To check the quadrangle axiom, first take an extended line
$L\cup\{\infty_\alpha\}$. An old point off $L$ sees $\infty_\alpha$
precisely when it has no neighbour on $L$. A point $\infty_\beta$
with $\beta\ne\alpha$ sees the unique point in $L\cap C_\beta$ if
this intersection is nonempty, and otherwise sees $\infty_\alpha$.
When present, $p$ sees just $\infty_\alpha$. Finally, on a line
through $p$, an old point sees exactly one class point by the
partition property, and a class point off that line sees just $p$.

If $h=s$, the $n(t+1)/(qd)=qt+1$ new points form an ovoid.
If $h=q$, the deleted set is $p$ together with its neighbours.
In either deletion, the shortened lines through a deleted point
other than the centre $p$ in case~(a) form a class. They are
parallel by the quadrangle axiom, and there are exactly $d$ of them.
Moreover, on a line through $p$ the sets $C_\alpha$ for the other
$q$ points are pairwise disjoint, since an old point has a unique
neighbour on that line. This forces the groups in case~(a).
Since $q\ge2$, each shortened line determines its original line.
An isomorphism therefore extends uniquely by its action on the classes
and, in case~(a), by mapping $p$ to the corresponding point.
\end{proof}

In particular, if $\cS$ is a $\GQ(q,q^2-q)$ with an ovoid $O$,
restriction gives $\Aut(\cS)_O\cong\Aut(\cS\setminus O)$.
Figure~\ref{fig:petersen} shows how the five parallel classes of the
Petersen graph~\cite[p.~184]{vanhove} recover an ovoid of
$\GQ(2,2)$~\cite[p.~913]{makhnev99}.

\begin{figure}[htb]
\begin{minipage}[c]{0.43\textwidth}
\centering
\begin{tikzpicture}[scale=0.72,
  old/.style={circle,draw=ink,fill=paper,line width=0.7pt,inner sep=0pt,minimum size=5.2pt},
  new/.style={rectangle,draw=ink,fill=wadaB,line width=0.7pt,inner sep=0pt,minimum size=5.6pt},
  ln/.style={draw=muted,line width=0.6pt},
  cls/.style={draw=wadaA,line width=1.7pt}]
\pgfmathsetmacro{\Ro}{2.0}
\pgfmathsetmacro{\Ri}{0.95}
\pgfmathsetmacro{\Rm}{\Ro*cos(36)}
\pgfmathsetmacro{\Hh}{(\Rm*\Rm-\Ri*\Ri)/(2*(\Rm-\Ri*cos(108)))}
\pgfmathsetmacro{\Rr}{\Rm-\Hh}
\pgfmathsetmacro{\Ph}{atan2(\Ri*sin(108),\Ri*cos(108)-\Hh)}
% panel (a): the Petersen graph
\begin{scope}
\foreach \i in {0,...,4} {
  \coordinate (v\i) at (90+72*\i:\Ro);
  \coordinate (u\i) at (90+72*\i:\Ri);
  \coordinate (m\i) at (126+72*\i:\Rm);
}
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/0} \draw[ln] (v\i)--(v\j);
\foreach \i/\j in {0/2,2/4,4/1,1/3,3/0} \draw[ln] (u\i)--(u\j);
\foreach \i in {0,...,4} \draw[ln] (v\i)--(u\i);
\draw[cls] (v0)--(v1);
\draw[cls] (v3)--(u3);
\draw[cls] (u2)--(u4);
\foreach \i in {0,...,4} { \node[old] at (v\i) {}; \node[old] at (u\i) {}; }
\node[text=ink] at (0,-2.25) {(a)};
\end{scope}
% panel (b): GQ(2,2) with the ovoid
\begin{scope}[xshift=4.8cm]
\foreach \i in {0,...,4} {
  \coordinate (v\i) at (90+72*\i:\Ro);
  \coordinate (u\i) at (90+72*\i:\Ri);
  \coordinate (m\i) at (126+72*\i:\Rm);
}
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/0} \draw[ln] (v\i)--(v\j);
\foreach \i/\j in {0/3,1/4,2/0,3/1,4/2} \draw[ln] (m\i)--(v\j);
\foreach \i in {0,...,4} {
  \pgfmathsetmacro{\Th}{126+72*\i}
  \draw[ln] ($(\Th:\Hh)+(\Th-\Ph:\Rr)$) arc[start angle=\Th-\Ph,end angle=\Th+\Ph,radius=\Rr];
}
\draw[cls] (v0)--(v1);
\draw[cls] (m0)--(v3);
\draw[cls] ($(126:\Hh)+(126-\Ph:\Rr)$) arc[start angle=126-\Ph,end angle=126+\Ph,radius=\Rr];
\foreach \i in {0,...,4} { \node[old] at (v\i) {}; \node[old] at (u\i) {}; \node[new] at (m\i) {}; }
\node[text=accent,anchor=south east] at ($(m0)+(-0.05,0.05)$) {$\infty_{\alpha}$};
\node[text=ink] at (0,-2.25) {(b)};
\end{scope}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{0.54\textwidth}
\caption{\color{ink}Completing the Petersen graph.
In (a) the three thick edges form a parallel class $\alpha$.
Rotating them gives the four other classes.
In (b) the three corresponding lines pass through $\infty_\alpha$.
Each segment or arc contains two circles and one square.
The five squares form an ovoid of the $\GQ(2,2)$.}
\label{fig:petersen}
\end{minipage}
\end{figure}

A \emph{geometric hyperplane} is a proper subset of the points meeting each
line in one point or the entire line. Its complement in a generalized
quadrangle is called an \emph{affine generalized quadrangle}~\cite{pralle}.

\begin{corollary}\label{cor:affine}
A proper $\PQ(s,t,\mu)$ satisfies $\mu=st/(s+1)$ if and only if it is
the complement of a geometric hyperplane in a $\GQ(s+1,t)$.
\end{corollary}
\begin{proof}
Both deleted sets in Theorem~\ref{thm:completion} are geometric
hyperplanes by the quadrangle axiom. Conversely,
suppose we have deleted a geometric hyperplane. By properness, some
point $x$ off a shortened line $L$ has no neighbour on $L$.
Then $x$ was collinear with the deleted point $z$ of $L$.
The $s$ remaining neighbours of $x$ on $xz$ have no neighbour on $L$,
whereas each of its other $st$ neighbours has exactly one, by the
quadrangle axiom. Counting common neighbours of $x$ and the points
of $L$ gives $(s+1)\mu=st$.
\end{proof}

We determine which hyperplanes give proper partial quadrangles.
For the converse we use Shult's count~\cite{ss}, \cite[1.8.3(b)]{pt}
to prove the deletion results of Cameron and Makhnev together.

\begin{proposition}\label{prop:delete}
Let $H$ be a geometric hyperplane of a $\GQ(q,t)$, where $q\ge2$.
Deleting $H$ gives a proper partial quadrangle if and only if
\begin{enumerate}
\item[(a)] $t=q^2$ and $H$ consists of a point and its neighbours, or
\item[(b)] $t=q^2-q$ and $H$ is an ovoid.
\end{enumerate}
\end{proposition}
\begin{proof}
Suppose the result is a proper partial quadrangle. By
Corollary~\ref{cor:affine} and Proposition~\ref{prop:two}, $t=q^2$ or
$q^2-q$. If $L$ loses the point $z$, then $C_L$ consists of the
surviving neighbours of $z$. Thus $z$ lies on $|C_L|/q=d$ lines
that survive, and these give exactly one parallel class.
The number of points of $H$ on surviving lines is therefore the
number of classes, $n(t+1)/(qd)$.
Comparing this with $|H|=(q+1)(qt+1)-n$, we find that for $t=q^2$
all but one of the $q(t+1)+1$ points of $H$ occur. Every line through
the remaining point lies in $H$, giving~(a). For $t=q^2-q$ all $qt+1$
points occur, each on $d=t+1$ surviving lines, giving~(b).

Conversely, in either case put $h=t/q$ and $d=1+(q-1)(h+1)$.
Every remaining point is on $t+1$ shortened lines of size $q$,
and axiom~(i) is inherited. Fix such a point $x$ and let $T$ be
its $t+1$ neighbours in $H$. Let $Y$ consist of the remaining points
distinct from and noncollinear with $x$. In both cases
\[
 |Y|=q^2t-(|H|-t-1)=q(q-1)(t+1).
\]
Each $z\in T$ lies on $d$ surviving lines, so has $q(d-1)$ neighbours
in $Y$. For distinct $z,z'\in T$, each surviving line through $z$
other than $xz$ contains a unique neighbour of $z'$, necessarily in $Y$.
Thus $z,z'$ have $d-1$ common neighbours in $Y$.

Choose $y$ uniformly from $Y$ and let $\nu$ count its neighbours in $T$. Then
\[
 \mathbb E[\nu]=\frac{(t+1)q(d-1)}{|Y|}=h+1,\qquad
 \mathbb E[\nu(\nu-1)]=\frac{(t+1)t(d-1)}{|Y|}=h(h+1).
\]
The variance is zero. Hence $x$ and every $y\in Y$ have exactly
$t+1-(h+1)=(q-1)h$ common neighbours after deletion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:bound} gives the bound. At equality,
Theorem~\ref{thm:completion} gives case~(a) or a $\GQ(q,q^2-q)$ with
an ovoid. Swartz~\cite[Theorem~1.1]{swartz} rules out the latter for
$q\ge3$. Thus the ovoid case gives a $\PQ(1,2,1)$ whose point graph
has parameters $(10,3,0,1)$. This is the Petersen graph~\cite[Section~10.3]{bvm}.
Indeed, the six vertices at distance two from any vertex induce a
$2$-regular graph without triangles, hence a hexagon. Each of the three
neighbours of the vertex joins two opposite vertices of the hexagon,
since there are no triangles or $4$-cycles. This determines the graph.
Conversely the Petersen graph attains the bound, and
Proposition~\ref{prop:delete} gives equality in case~(a).
\end{proof}

We obtain the following corollary, which also depends on Swartz's preprint.

\begin{corollary}\label{thm:family}
There is no $\PQ(q-1,q^2-q,(q-1)^2)$ for any integer $q\ge3$.
\end{corollary}

For $q=3$ we recover the theorem of Wilbrink and Brouwer~\cite{wb}
excluding a strongly regular graph with parameters $(57,14,1,4)$.
Each edge would lie in a unique triangle, giving a $\PQ(2,6,4)$
with the triangles as lines.
For $q=4$ we exclude a strongly regular graph with parameters
$(196,39,2,9)$ \emph{whose neighbourhoods are disjoint unions of
thirteen triangles}. Under this hypothesis every edge belongs to a
unique $4$-clique, giving a $\PQ(3,12,9)$. In each case axiom~(i)
holds because the common neighbours of an edge already lie on its
line. Makhnev~\cite{makhnev} found the parameters $(196,39,2,9)$ by deleting a
$49$-coclique from a strongly regular graph with the parameters of the point
graph of a $\GQ(4,12)$. For these two orders the earlier exclusions of $\GQ(3,6)$ by
Dixmier and Zara~\cite[6.2.2]{pt} and of $\GQ(4,12)$ by Plummer and
Kova\v{l}~\cite[Theorem~1.2]{pk} also suffice. Before Swartz's theorem, Adm et
al.~\cite[Theorem~5.1 of the arXiv version]{adm} had already excluded
ovoids for infinitely many $q$, including all $q\equiv3\pmod8$.

\subsection*{Lean Verification}
We have verified all the numbered results of this paper in Lean, starting from
the incidence axioms; the project is in the ancillary folder \texttt{anc/lean},
with the main statements in \texttt{PQS.lean}.
Corollary~\ref{thm:family} and the equality case of Theorem~\ref{thm:main}
depend on Swartz's theorem~\cite[Theorem~1.1]{swartz}, so the project includes
\href{https://doi.org/10.5281/zenodo.25728719}{Swartz's own Lean proof}, which we
ported from Lean~4.19 to Lean~4.28.

\section*{Acknowledgements}
This paper is part of a larger project on strongly regular graphs whose existence is open.
The computations of that project ran in 2026 on Snellius, the Dutch national supercomputer. The proofs in this paper do not depend on them.
The author used Claude at a reduced price through Anthropic's program for scientists, and Antigravity through Google's free six-month access for researchers.

\paragraph{AI statement.}
ChatGPT and Codex (Astra 6, 6.2 and 6.3) found the results and proofs in this paper, using the output of computations that Claude managed on Snellius.
Claude (Opus 5.6 and Fable 5.2) later simplified the proof for the ovoid case and put the main theorem in its present form.
Codex subsequently gave a common proof for both families and revised the exposition.
Codex and Claude wrote most of the text, and Codex wrote the Lean proofs.
The author checked all the proofs and takes full responsibility for the paper.

\end{document}